\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{144D64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Undecidable contour closure in a fixed two-dimensional lattice model},pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1},pdfkeywords={contours, ground states, undecidability, effective subshifts, Ising interactions}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}

\newcommand{\Z}{\mathbb Z}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperdoi}{\\[3pt]\small\doi{10.5281/zenodo.25470517}}

\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother
\title{\bfseries Undecidable contour closure in a fixed\\two-dimensional lattice model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\quad
\href{https://orcid.org/0000-0002-6999-3691}{\small ORCID 0000-0002-6999-3691}}
\date{\normalsize December 2026\quad Working paper, v1\paperdoi}
\begin{document}
\maketitle
\begin{abstract}
We construct a finite-range classical spin model on the square lattice
in which a scalar field selects whether all contours close or all extend
to infinity. The interaction, the charge coupled to the field and the
sign whose contours we follow are fixed. On a computable open interval
about $1/n$, every stationary energy minimizer gives the same sign law.
Under that law, almost surely every dual vertex has degree two.
If machine $n$ first halts at time $t$,
all contours have length $2(t+2)$. Otherwise all are bi-infinite.
Thus closure is undecidable even though every finite sign marginal
is uniformly computable from the index and the sites. The construction uses intersections of marked
lines to select a spacing and a local energy bound to exclude defects
at finite cost. In a separate family of periodic Ising systems we
reverse a single bond. The cells containing changed spins form a finite
segment or a ray in the limit of centered free squares. Deciding whether
their boundary closes is again undecidable.
\end{abstract}

\section{Two questions about contours}

Consider horizontal stripes of minus signs separated by rows of plus
signs. Replacing every $p$th column by plus signs cuts each stripe into
pieces of length $p-1$. Each piece now has its own closed perimeter.
A window meeting $k$ columns misses all cuts with probability at least
$1-k/p$ if the cut position is uniform modulo $p$. Even a very accurate
description of a finite window can therefore leave the fate of a
contour unclear. We realize this distinction in a single lattice model
in which the presence of cuts encodes halting.

Let $\omega\in\mathcal A^{\Z^2}$ be a configuration on a finite alphabet.
Use a local energy $H_0$ depending on finitely many sites near the
origin and two functions of one letter, a charge $q$ and a sign $s$.
The same local energy is used at each translate. For a stationary
(translation-invariant) law $\mu$ write
\[
  e_h(\mu)=\E_\mu[H_0(\omega)-h q(\omega_0)].
\]
Minimization is over all stationary laws. In the dual square lattice
retain exactly the edges crossing nearest-neighbor bonds whose endpoint
signs differ. We call the components of this graph contours when every
vertex has degree two.

Fix an effective enumeration $(M_n)_{n\ge2}$ of Turing machines on
blank tape, with the initial state at time zero.

\begin{theorem}[One fixed interaction]\label{thm:fixed}
There exist $\mathcal A,H_0,q,s$ as above, with $H_0$ finite and
integer-valued, $q\in\{0,1,2\}$ and $s\in\{-1,1\}$, and pairwise
disjoint open intervals $I_n$ centered at $1/n$ with uniformly
computable rational endpoints, such that the following hold.
\begin{enumerate}
\item Throughout $I_n$ the set of stationary minimizing laws is constant
and the minimum energy per site is $1/n^2-2h/n$.
\item All these laws induce the same sign law. Almost surely every dual
vertex has degree two. If $M_n$ first halts at time $t\ge0$, every
contour is a simple cycle of length $2(t+2)$. If it never halts, every
contour is bi-infinite.
\item Given $n$, a finite set of sites and a positive rational tolerance,
one can compute a rational law for their signs within that tolerance in
total variation.
\end{enumerate}
Consequently no algorithm on input $n$ decides closure through a fixed
dual vertex, or even approximates the probability of a bi-infinite
contour there with absolute error strictly below $1/2$.
\end{theorem}

The field acts on markers that set the scale of a computation.
The sign is a different observable of the same letter. The minimum
at $h=1/n$ is exactly $-1/n^2$ in both outcomes. A single finite
penalty for violating a local rule suffices even as the selected
markers become arbitrarily sparse.

Our second question concerns a change of ground state after a local
perturbation. Here the input includes the interaction. A cell at each
$i\in\Z^2$ contains finitely many Ising spins, with integer pair
couplings within cells and between side neighbors, repeated by
translation. There are no fields. We keep whole cells in
$\Lambda_N=[-N,N]^2\cap\Z^2$ and all interactions internal to this
square. A ground pair consists of two minimizers related by simultaneous
spin reversal. To compare two pairs, orient each by fixing a specified
reference spin in the central cell to $+1$.

\begin{theorem}[Reversal of one bond]\label{thm:bond}
From a deterministic machine with one head on a blank two-way tape,
moving at most one site per step and first halting at
$T\ge1$ (with $T=\infty$ for nonhalting), one can compute a periodic cell interaction as
above and designate one nonzero intracell coupling at the origin.
Before and after reversing that coupling, each $\Lambda_N$, $N\ge0$,
has exactly one ground pair. The oriented minimizers converge locally
to infinite-volume ground configurations. They differ in precisely one
spin in each cell of
\[
  \{(0,y):0\le y<T\}
\]
and nowhere else. Thus it is undecidable whether the boundary of the
union of unit squares centered at the changed cells closes when traced
from the bottom edge.

In the original system the minimum energy with the reversed bond's
spin product constrained to its opposite value exceeds the unconstrained
minimum by $4$ if $N=0$. For $N\ge1$ the excess is $12$ if $T\le N$
and $8$ otherwise. Distinguishing its two limits is undecidable.
\end{theorem}

Here and below, local convergence means eventual agreement on each
fixed finite window, and a ground configuration admits no energy
decrease by a finite modification. A preparatory step ensures $T\ge1$
without affecting the halting decision. The second contour lives on
the plane of cells. The interaction graph can be nonplanar, and the
boxes select particular limits without requiring uniqueness on the
plane.

\paragraph{Relation to earlier constructions.}
Gu, Weedbrook, Perales and Nielsen \cite[Secs.~IV--V]{gu} study how
computation appears in ground configurations and macroscopic observables.
For a geometric comparison, the domino snake problems ask about the
existence of paths admitting compatible labels, including bi-infinite
paths and cycles \cite[Theorem~1 and preceding definitions]{ab}.
In Theorem~\ref{thm:fixed} the sign law is prescribed by minimization,
and the question concerns the component through any specified vertex.

Mi\k{e}kisz \cite[Sec.~4, Prop.~2 and Eqs.~(16)--(17) of the preprint]{mie}
uses horizontal and vertical markings, an intersection cost and
chemical potentials to select line densities. The same work counts
defects in squares to control the energy gain from unequal densities
\cite[Prop.~4 and Theorem~3]{mie}. We use the same quadratic dependence
of intersection density on line density. Here the spacings range over
unbounded integer periods encoding programs. We prove a pointwise
bound on a square of the selected side length by counting all diagonal
steps anchored in it. A compactness argument then turns exact local
charge counts into computable field intervals. The theorem of Durand,
Romashchenko and Shen \cite{drs-2010} supplies the finite rules that relate
the spacing of the lines to that of the cuts.

Bausch, Cubitt and Watson \cite[Theorem~2.1]{bcw} encode halting on
parameter intervals in a quantum phase diagram. In our classical model
the parameter enters linearly through a site charge, and the decision
concerns an infinite path. The distinction from local questions is
important. Fawzi, Fawzi and Scalet \cite[Theorems~1.2 and~1.4]{ffs}
give converging bounds on equilibrium expectations of local observables
and a decision procedure under a strict threshold promise. Here we can
approximate the joint law on any finite set directly, with an error
bound in terms of the time spent simulating the machine.

Encoding computation histories in finite squares is familiar from
Cubitt, P\'erez-Garc\'ia and Wolf \cite[Sec.~2.2, Lemma~8]{cpw}
and Bausch et al.\ \cite[Fig.~4 of the preprint]{bausch}.
For Theorem~\ref{thm:bond} we use the corners of a free square to
initialize a history at its center. Each running step allows one
more spin to change. The energy at the upper end of a run makes the
entire allowed segment the unique optimal response once the central
spin product changes.

\section{From marker spacing to stripe length}\label{sec:rule}

A binary sequence on $\Z$ has spacing $m$ if its ones occupy exactly
one residue class modulo $m$. Our first layer has two binary sequences
$u,c$, one marking columns and the other specifying cuts. To obtain
finite rules in the plane we first describe the allowed sequences by
a computably enumerable list of forbidden finite words.

Forbid adjacent ones in each sequence. Whenever two consecutive ones
in $u$ are at distance $m$, require the preceding and following ones
to be present at the same distance. This is a finite test for each $m$,
including zeros between the specified ones. Iterating in both directions
shows that $u$ either has spacing $m\ge2$ or has at most one mark.

A witnessed gap of size $m$ between consecutive marks imposes the
following rules everywhere on $c$.
\begin{itemize}
\item For each $k\ge1$, if $M_m$ has not halted at any of the times
$0,\ldots,k-1$, forbid any two cuts at distance at most $k+1$.
\item On seeing the first halt at $t$, require exactly one cut in
every interval of $p=t+2$ consecutive sites.
\end{itemize}
Each conditional prohibition is effective. Enumerate the witness,
the finite simulation, the offset of the violation and all completions
of their joint finite window. Dovetail these enumerations. A halt at
$t$ leaves previous distance prohibitions only up to $t+1$, including
the adjacency ban for $t=0$. Subtracting the counts in two consecutive
$p$-windows forces $p$-periodicity, so $c$ has spacing $p$. Without
a halt, $c$ has at most one cut. With no witnessed gap in $u$ only
the adjacency ban applies to $c$. Thus every allowed $u$ has an extension.

The resulting set of pairs is an effectively closed one-dimensional
subshift, meaning a shift space specified by such an enumeration.
By \cite[Theorem~1 and the definition of $L$, p.~1 of the preprint]{drs-2010}
there is a finite alphabet with a finite square rule in the plane
and a letter map whose output is constant in each column, with
horizontal sequences exactly the allowed pairs. In particular every
allowed pair has a full-plane realization. We use this one fixed
rule twice. In the first copy write $u,c$ for its output. Rotate an
independent copy through a right angle, write $v$ for its marker,
now constant along rows, and ignore its cut output. The second copy
ensures that the row markers too have a common spacing whenever there
are at least two. No rule table depends on the input $n$.

Add a bit $w$ subject to
\begin{equation}\label{eq:diag}
 w(x+1,y+1)-w(x,y)=u(x,y)-v(x,y).
\end{equation}
If both marker sequences have spacing $m$, they can have arbitrary
phases. On each northeast diagonal their pulses coincide or alternate.
In the latter case set $w=0$ just before a positive increment and
$w=1$ just before a negative increment, keeping it constant across
zero increments. Coincident pulses allow constant $w$. This solves
\eqref{eq:diag} independently on every diagonal. Conversely, on any
legal configuration, telescoping shows that the counts of marked
columns and marked rows in any two intervals of the same length
differ by at most one. Indeed these intervals are the projections
of a square and the sum uses one step from each diagonal site.

Finally a bit $b$ is constant on rows and alternates vertically.
Define the sign by
\[
  s=-1\quad\Longleftrightarrow\quad b=0\ \text{ and }\ c=0 .
\]
Let $d$ count the failed tests anchored at a site. Include both
copies of the square rule, the parity tests, \eqref{eq:diag} and
explicit tests of vertical constancy of $u$ and horizontal constancy
of $v$. Direct the last two tests north and east, and anchor the
diagonal test at its southwest endpoint. A configuration is legal
if $d=0$ everywhere. We use
\begin{equation}\label{eq:energy}
 H_0=uv+5d,\qquad q=u+v .
\end{equation}
All alphabet letters remain available at finite cost.

\section{Selection by the field}\label{sec:field}

On legal configurations the two marker densities agree, say at $a$.
The density of intersections is $a^2$ since the two counts multiply
on every square. This suggests minimizing $a^2-2ha$. The difficulty
is that a broken line may avoid many intersections. We bound the
advantage of broken lines before taking any expectations.

For a square $S$ of $n$ by $n$ sites define
\[
 g_S=\sum_{i\in S}\bigl(u_i v_i-(u_i+v_i)/n+1/n^2+5d_i\bigr),
 \qquad Q_S=\sum_{i\in S}(u_i+v_i).
\]
All tests anchored in $S$ enter, even if their support extends outside.

\begin{lemma}[Cost of defects]\label{lem:defect}
Every configuration satisfies $g_S\ge 2\sum_{i\in S}d_i$.
\end{lemma}
\begin{proof}
Let $L$ count failures of the two line constancy tests with both
endpoints in $S$. Let $J$ count failures of \eqref{eq:diag} at the
$n$ sites of the main northeast diagonal, including the step from the
last site to the exterior. Write $D=L+J\le\sum_{i\in S}d_i$.

Discard each column with a failed $u$ test and each row with a failed
$v$ test, a total of $B\le L$ lines. Let $U,V$ count intact occupied
columns and rows, respectively. Their intersections give
\[
 \sum_{i\in S}u_i v_i\ge UV,\qquad Q_S/n\le U+V+B .
\]
In the diagonal sum of $u-v$ each intact line contributes its bit
once, and the total error from discarded lines is at most $B$.
Each failed diagonal equation contributes a residual of magnitude
at most two. The difference between the final and initial $w$ bits
has magnitude at most one. Thus
\[
 |U-V|\le 1+B+2J\le 1+2D .
\]
The last step out of $S$ is what includes the final row and column in
this estimate. We obtain
\[
 g_S-5\sum_{i\in S}d_i\ge (U-1)(V-1)-B\ge -3D .
\]
Indeed a negative product requires one count to vanish and the other
is then at most $1+2D$. This proves the bound.
\end{proof}

\begin{lemma}[Zero excess and local charge]\label{lem:charge}
At $h=1/n$ the minimum is $-1/n^2$. The minimizing stationary laws
are precisely those supported on legal configurations with both marker
spacings $n$. On any configuration where $g_S=0$ for every translate
of the square, $Q_S=2n$ on every translate.
\end{lemma}
\begin{proof}
Stationarity gives $\E_\mu g_S=n^2(e_{1/n}(\mu)+1/n^2)$.
Take a legal realization with spacing $n$ in both directions as
constructed above. Every square has one marked line of each kind
and hence $g_S=0$. A weak subsequential limit of the uniform averages
of point masses at its translates over growing squares is stationary
by the vanishing boundary fraction. It still has zero excess, since
$g_S$ is local. Lemma~\ref{lem:defect} now gives the minimum. In any
minimizing law all translates have zero excess simultaneously almost
surely, by nonnegativity and countability.

Consider any such pointwise zero configuration. It is legal by
Lemma~\ref{lem:defect}. On each square $g_S=(U-1)(V-1)$ exactly.
If a horizontal interval of length $n$ has $U\ne1$, then every vertical
interval of length $n$ has $V=1$, since we can pair it with that same
horizontal interval. The row density is then $1/n$. The count bound
from \eqref{eq:diag} forces the same column density. The marker rule
forces spacing $n$, contradicting $U\ne1$. Thus $U=1$ throughout.
Now the same density argument and the rotated marker rule give
$V=1$ throughout as well. This gives $Q_S=2n$ and proves the
characterization, since the converse was already checked.
\end{proof}

\begin{proposition}[Effective intervals]\label{prop:interval}
The stationary minimizing laws of Lemma~\ref{lem:charge} persist
unchanged on computable disjoint open intervals $I_n$ about $1/n$.
\end{proposition}
\begin{proof}
Anchor $S$ at the origin and write $g=g_S$, $Q=Q_S$.
Search over $R\ge0$ for a radius such that
\[
  g_{S+x}=0\ \text{ for every }x\in[-R,R]^2\cap\Z^2
  \quad\Longrightarrow\quad Q=2n .
\]
Each test takes finite enumeration on the union of the supports.
If no radius worked, extend a counterexample at each radius
arbitrarily to the plane. Compactness gives a subsequential limit
violating Lemma~\ref{lem:charge}, since each fixed test and the
charge are local. Thus the search terminates using only the fixed
finite tables and $n$.

Since $ng$ is a nonnegative integer, a union bound and stationarity
give for any stationary $\mu$
\[
 \bigl|\E_\mu Q-2n\bigr|
 \le 2n^2\mu(Q\ne2n)
 \le 2n^3(2R+1)^2\E_\mu g .
\]
For $h=1/n+\epsilon$ the expected square energy above that of an old
minimizer is $\E_\mu g-\epsilon(\E_\mu Q-2n)$. It is at least
$\E_\mu g/2$ whenever $|\epsilon|<\delta_n$, where
\[
 \delta_n=\min\left\{\frac1{4n^3(2R+1)^2},\frac1{3n(n+1)}\right\}.
\]
It vanishes for all old minimizers. The second bound separates the
intervals $I_n=(1/n-\delta_n,1/n+\delta_n)$ by the gaps between
consecutive centers. The mean energy there is
$-1/n^2-2\epsilon/n=1/n^2-2h/n$.
\end{proof}

\paragraph{Ground configurations and thermal limits.}
Any stationary law supported on ground configurations minimizes
$e_h$. Indeed, replace the inside of a square of side $r$ by the
restriction of an independent minimizing sample. The energy change
is nonnegative. Its expectation is $r^2$ times the difference of
mean energies (replacement minus original), up to $O(r)$ for terms
near the boundary, by finite range and boundedness. Divide by $r^2$
and let $r$ grow. Likewise every weak accumulation point of stationary
thermal equilibrium laws as inverse temperature $\beta\to\infty$
minimizes $e_h$. For example, conditional on the exterior, the Gibbs
law inside the square minimizes mean energy minus entropy divided by
$\beta$, by nonnegativity of relative entropy. Compare with the same
replacement and bound the entropy by $r^2\log|\mathcal A|$. Sending
$r$ to infinity first gives excess mean energy at most
$\log|\mathcal A|/\beta$. Local energy is weakly continuous.
We evaluate connectivity in the resulting minimizing law, without
passing a contour event through the weak limit.

\section{The sign law and its contours}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.60cm,y=0.57cm,line width=0.5pt,font=\small]
\foreach \y in {0,2,4}{
  \foreach \x in {0,...,10,12,13,14,15,16,17,18,19,20,21,22}{
    \node[black!70] at (\x,\y) {$+$};}}
\foreach \y in {1,3}{
  \foreach \x in {0,5,10}{\node[black!70] at (\x,\y) {$+$};}
  \foreach \x in {1,6}{
    \draw[fill=ink!8,draw=ink,line width=1.2pt] (\x-.5,\y-.5) rectangle (\x+3.5,\y+.5);}
  \fill[ink!8] (11.62,\y-.5) rectangle (22.38,\y+.5);
  \draw[ink,line width=1.2pt,<->] (11.35,\y-.5) -- (22.65,\y-.5);
  \draw[ink,line width=1.2pt,<->] (11.35,\y+.5) -- (22.65,\y+.5);
  \foreach \x in {1,2,3,4,6,7,8,9,12,13,14,15,16,17,18,19,20,21,22}{\node at (\x,\y) {$-$};}}
\node at (5,4.9) {Cuts every five columns};
\node at (17,4.9) {No cuts};
\end{tikzpicture}
\caption{The signs occupy sites and the solid lines follow dual edges.
At left, the cuts at columns $0,5,10$ give contours of length ten.
At right, each boundary line continues in both directions.}
\label{fig:cuts}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Proposition~\ref{prop:interval} fixes the marker spacing at $n$ almost
surely. In every plaquette one row has two plus signs and the other
has one or two minus signs, since adjacent cuts are forbidden. Hence
two edges of the plaquette change sign. Every dual vertex has degree
two, with no choice of pairing.

If $M_n$ halts at $t$, put $p=t+2$. Each minus run has $p-1$ sites
and its dual perimeter is a simple rectangle of height one and width
$p-1$ (Figure~\ref{fig:cuts}). These perimeters are separated even
at their vertices, exhaust the contour edges and have length $2p$.
This includes $p=2$. Translation by one column cycles the cut residue
modulo $p$ and preserves row parity. Translation by one row switches
parity and preserves the residue. Stationarity forces the joint uniform
law on all $2p$ choices.

If $M_n$ never halts there is at most one cut. Even a single cut leaves
bi-infinite paths, since each half-stripe joins its two boundary rays
at the cut. Under stationarity each integer has the same probability of
being the unique cut, so by disjointness this probability is zero.
Only the uncut stripes remain, with uniform row parity. This proves
uniqueness of the projected law without a uniqueness assertion for
the auxiliary variables.

To compute a marginal meeting $k$ columns, simulate times
$0,\ldots,M-1$ with $M\ge1$. If a halt is seen, use the exact finite
mixture. Otherwise return uncut stripes with uniform parity. If a
later halt occurs, couple the parities and use the uniform cut phase.
The probability that the samples differ on the chosen set is at most
$k/p\le k/M$. Taking $M$ large enough proves the asserted total
variation approximation. Finally the infinite-contour probability
is zero on halting and one otherwise. Either proposed algorithm
would decide blank-tape halting.
\end{proof}

\section{A computation initialized by a free square}\label{sec:history}

We now turn to Theorem~\ref{thm:bond}. No infinite-plane lifting theorem
will be needed. We first specify finite labels by nonnegative local tests
with a unique legal labeling of each $\Lambda_N$. The goal is to mark
the cells
\begin{equation}\label{eq:active}
 A_N=\{(0,y):0\le y\le m\},\qquad m=\min(N,T-1),
\end{equation}
with $m=N$ when $T=\infty$. The coordinates in this formula will be
deduced from neighboring labels and missing edges.

\begin{lemma}[Deterministic history]\label{lem:history}
There is an effective finite label set $\mathcal L$ with an active
subset and fixed integer site and nearest-cell tables whose sum on
each free square has a unique zero labeling. Its active cells are
$A_N$, and its labels stabilize on every fixed window. For binary
indicators $x_{ia}$ of label $a$ at cell $i$, extend site tables
linearly and cell-edge tables bilinearly, allowing linear endpoint
terms on edges. With the added penalty
\[
 U=\sum_i\left(\sum_{a\in\mathcal L}x_{ia}-1\right)^2
\]
the full penalty $P$ satisfies $P\ge U$ even for invalid binary vectors.
\end{lemma}

\begin{proof}
A failed local test costs one. We use the boundary counting idea in
the constrained checkerboard construction of \cite[Prop.~D.3]{bcw}.
To implement a nonnegative unary test
$f$ only on the side facing direction $e$, include it at all sites
and subtract it on every existing edge in direction $e$ at its source.
For labels $\ell_i$ the result is
\begin{equation}\label{eq:side}
 \sum_i f(\ell_i)-\sum_{i:\,i+e\in\Lambda_N} f(\ell_i)
 =\sum_{i:\,i+e\notin\Lambda_N} f(\ell_i).
\end{equation}
For each direction give a cell a flag. A present neighbor forces the
flag to zero by an edge test. The side test forces it to one in the
absence of a neighbor. Opposite flags may both be one for $N=0$.

\smallskip\noindent\textbf{Finding the center.}
Seed a bit at the southwest corner. Elsewhere copy the southwest
neighbor's bit, using zero for missing input. To implement this with
side neighbors, each site stores a relay equal to its west neighbor's
bit or zero at the west side. Above the bottom row the bit equals the
southern neighbor's relay. On the bottom row it equals the west-side
flag. Reflection gives a second bit from the southeast corner.
Induction produces precisely the diagonals $x=y$ and $x=-y$. Their
unique intersection signals initialization at the origin.

\smallskip\noindent\textbf{Computing northward.}
Use a two-way tape with a single head that moves at most one site per
step. Each site records a symbol, possibly with the state of a head.
It also stores copies of its immediate neighbors' tape entries on its
row, checked horizontally, with blank defaults at missing neighbors.
A headless blank triple updates to blank. On triples from a valid
one-head tape, the old head writes a symbol and the moving head brings
its new state to the chosen site. Thus the triple below each site
determines its new entry by a finite table. Complete this table
arbitrarily on impossible triples. A halted head stays in place.

The bottom row is blank and the vertical edge above each lower triple
checks the update, with one override taking precedence over both rules.
At the diagonal intersection place the initial head on blank tape.
Consequently the rows below it are blank and row zero starts the
computation, also for $N=0$. At time $y<N$ after initialization the
head is at horizontal distance at most $y$ from the origin, so every
next update fits. The rows through $N$ give exactly the desired run.

\smallskip\noindent\textbf{Marking the running times.}
Make one bit equal to one at the intersection and propagate it north
by copying from below, using zero for absent input away from the seed.
Propagate a second bit south in the same way. Their union locates the
central column. A horizontally constant bit, fixed there to the value
of the northward mark, indicates whether the row has started.
A second horizontally constant bit is zero on unstarted rows and is
set on started rows by the unique head to indicate a nonhalted state.
A label is active exactly when its northward mark and running bit
are both one. This gives \eqref{eq:active}. These instructions determine
all labels uniquely. On a fixed window the side flags eventually vanish,
the diagonals and marks stabilize, and only a fixed finite prefix of
the computation and its neighboring entries is needed.

Finally use one indicator for each possible complete label. Ordinary
site and edge failures have nonnegative table coefficients. In
\eqref{eq:side} use the very same linear form
$\sum_a f(a)x_{ia}$ for both occurrences of $f(\ell_i)$, including
the subtraction on the edge. Cancellation is then exact for arbitrary
binary indicators. All surviving costs are nonnegative, proving
$P\ge U$. Equality to zero requires one label per cell and all the
tests above.
\end{proof}

\section{The response to one reversed pair}\label{sec:response}

Use a reference spin $r_i$ and a spin $\sigma_{ia}$ for each label in
each cell. Add a response spin $\tau_i$ and write
\[
 x_{ia}=\frac{1+r_i\sigma_{ia}}2,\qquad
 d_i=\frac{1-r_i\tau_i}2,\qquad z_i=\sum_{a\ {\rm inactive}}x_{ia}.
\]
Here $d_i$ denotes a response bit in the new model. With correct
labels, $z_i$ is one off $A_N$ and zero on it. Write $i\uparrow j$
for a northward cell edge. Define
\begin{align}
 F&=8\sum_i z_i d_i+
 \sum_{i\uparrow j}\bigl(2|d_i-d_j|-z_j d_i\bigr),\label{eq:F}\\
 D&=\sum_i d_i-\sum_{i\uparrow j}d_j,\qquad
 E=100P+4F+4D .\label{eq:E}
\end{align}
Thus $D$ counts ones on the bottom row. A vertical disagreement
costs two in $F$. A one immediately below an inactive site earns a
discount of one. This discount will favor reaching the end
of the active segment.

\begin{lemma}[Pair interactions]\label{lem:pair}
Up to common additive constants, the energy $E$ can be implemented
on the minimizing reference orientations by periodic integer pair
interactions with free truncation. One additional spin per cell permits
a single bond reversal that adds $16-32d_0$ to this energy, with $0$
denoting the central cell.
\end{lemma}
\begin{proof}
At a site each quadratic of relative bits expands into constants
and spin pairs since $r_i^2=1$. On a vertical edge use
$2|d_i-d_j|=1-(r_i\tau_i)(r_j\tau_j)$. Every cell-edge polynomial
$B_{ij}$ in \eqref{eq:E}, including the subtractions in
\eqref{eq:side} and in $D$, has at most one relative spin product at
each endpoint in each expanded monomial. Replace it by
\[
          (B_{ij}-K)r_i r_j .
\]
Every resulting term is a cross-cell pair. For example
$-4d_j r_i r_j=-2r_i r_j+2r_i\tau_j$, so removing the edge removes
the entire subtraction. The factors $100$ and $4$ clear all
denominators. Choose an integer $K$ strictly larger than the maximum
absolute value of the edge polynomials over both directions and all
relative bits, including invalid assignments. For fixed relative
bits every edge strictly favors aligned references, and all edges
can be satisfied at once. The connected cell graph leaves exactly
the common orientation free, also for a single cell.

Add a spin $r'_i$ and the three terms
\[
       -J r_i r'_i-8 r'_i\tau_i+8 r_i\tau_i
\]
in each cell, with an integer $J>8$. Reverse only the coefficient
of $r'_0\tau_0$. In either system $r'_i=r_i$ strictly minimizes
over $r'_i$ since no other term involves it. The last two terms
cancel before reversal. Afterwards they contribute
$16r_0\tau_0=16-32d_0$ at the origin alone. The alignment argument
is unchanged. Thus the specified pair has a genuine nonzero
coupling and its sign is the only one changed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bond}]
First minimize $E$ at fixed $d_0$. The added reversal term is
constant in each such sector. With $q_j=\sum_a x_{ja}$ we have
$0\le z_j\le q_j$ for all assignments. Combine each incoming edge
$i\uparrow j$ of $F$ with the site term at $j$. For
$(d_i,d_j)=(0,0),(1,0),(0,1),(1,1)$ the four values are
\[
               0,\qquad 2-z_j,\qquad 2+8z_j,\qquad 7z_j .
\]
Bottom site terms are nonnegative. Since
$(z_j-2)_+\le(q_j-1)^2$, this gives $F\ge-U$. Lemma~\ref{lem:history}
and $D\ge0$ yield
\[
     E\ge100P-4U\ge96P .
\]
Any incorrect labeling therefore costs at least $96$, whereas
the correct-label choices below cost at most $12$ in either sector.

For correct labels a one at an inactive site can be erased. This saves
eight in $F$, loses at most four on the two vertical disagreements and
at most one on the outgoing discount. The incoming discount is unchanged,
$D$ cannot increase and the origin is active. All remaining ones thus
lie on $A_N$.

Suppose $N\ge1$. Now $D=0$. Each maximal nonempty run of ones costs
two in $F$ at its lower end. The upper end costs two if the run stops
before height $m$, one if it reaches $m<N$, and zero if it reaches
$m=N$. These costs add over runs. With $d_0=0$ the unique minimum
is all zeros. With $d_0=1$ the run starting at zero uniquely minimizes
by extending through $m$, with no further runs. Its cost in $E$ is
$12$ for $T\le N$ and $8$ for $T>N$. For $N=0$ there are no vertical
edges, $F=0$ on correct labels and $4D=4d_0$. This last term gives
a strict preference even in the one-cell square.

The original energy selects $d_0=0$. All the excesses lie strictly
between zero and $32$, so reversal selects $d_0=1$. On either fixed
value of the physical product $r'_0\tau_0$, reversing the coupling
adds a constant. Since the two minimizers realize opposite products,
each also minimizes the original energy subject to its own product.
This proves the claimed constrained excess.

Fixing $r_0=+1$ leaves one minimizer in each system. Exactly the
$\tau_i$ on $A_N$ differ. Lemma~\ref{lem:history} and \eqref{eq:active}
give stabilization on each finite window. Every fixed finite change and
its interaction neighborhood are eventually interior and stabilized.
Its nonnegative energy difference in the finite minimizers therefore
passes to each limit.

For finite $T$ the changed cells give a rectangle of width one and
height $T$. For $T=\infty$ the boundary consists of two infinite
vertical sides joined by the bottom edge. All tables and coupling
bounds were computed from the machine without knowing $T$. Thus
closure, or distinguishing limiting excess $12$ from $8$, decides
halting.
\end{proof}

\paragraph*{Author's note.}
OpenAI Codex developed the arguments and drafted the paper at the author's
direction. Separate Codex reviewers checked the underlying proof notes.
The cited theorems are used as stated. This working paper has not undergone
human peer review. It is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}